\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,longtable,graphicx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{hyperxmp}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{fancyhdr}
\theoremstyle{definition}
\theoremstyle{remark}

\fancypagestyle{plain}{\fancyhf{}\cfoot{\fontsize{8}{10}\selectfont Binder annotation fidelity\enspace\textperiodcentered\enspace Candler\enspace\textperiodcentered\enspace v1.1.0}\rfoot{\small\thepage}}
\hypersetup{keeppdfinfo=true,pdfauthor={Justin Candler},pdftitle={Binder Annotation Fidelity in Lean's NDJSON Exporter: A Cross-Toolchain Evaluation},pdfsubject={Research report, version 1.1.0},pdfkeywords={Lean, NDJSON, proof export, binder annotations, representation fidelity, reproducible benchmarks},pdfversionid={1.1.0},pdfdate={2026-12-14},pdfcopyright={Copyright 2026 Justin Candler. Text and original data: CC BY 4.0.},pdflicenseurl={https://creativecommons.org/licenses/by/4.0/},pdflang={en}}

\title{Binder Annotation Fidelity in Lean's NDJSON Exporter: A Cross-Toolchain Evaluation}
\author{Justin Candler\\\small Independent researcher, Nous Enterprises LLC\\\small ORCID: \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}}
\date{14 December 2026 --- Version 1.1.0}
\begin{document}\maketitle
\begin{abstract}
Lean's NDJSON exporter records binder names and annotations that kernel typing can ignore. We evaluate an existing structural-key remedy for two caches in the bundled exporter. On Lean 4.36.0 and the 7 December 2026 nightly, stock and matched-control builds lose binder information on selected closures. Changing both caches removes all discrepancies detected by normalized readback. A recovered four-way ablation shows why changing the expression index alone leaves a residual discrepancy in two of three probes. A separate inventory check validates 96 required fields across 18 demo exports and rejects four deliberately corrupted examples. These checks use archived evidence. They establish neither correctness of arbitrary exports nor a kernel soundness defect. On an M2 Mac, full-Mathlib exports increase by 1.78\% in raw bytes and 10.3\% in mean export time across three runs per build. Checker timing effects vary by checker and workload.
\end{abstract}
\noindent\textbf{Keywords:} Lean; serialization; structural equality; binder annotations; proof replay; reproducible benchmarks

\clearpage
\section{Problem and related reports}
Lean's exported proof streams support independent checking, cross-toolchain comparison and downstream tooling \citep{leanref,release435}. The NDJSON format records binder names and binder information, including explicit, implicit and instance-implicit arguments \citep{fmt}. The kernel's equality intentionally abstracts over binder names and annotations: these distinctions do not change the typing of the underlying dependent function. An exporter using the same coarser equality for deduplication can nevertheless lose information required by an annotation-sensitive consumer. We study this as a representation-fidelity issue, not a demonstrated kernel soundness defect.

The issue and proposed fix have direct prior art. On 24 October 2026, \texttt{ascrivener} reported export-order dependence of binder names and information in standalone \texttt{lean4export}, including its effects on content hashing, and proposed structural key equality \citep{issue58}. On 28 October \texttt{JoAdo07} opened PR 59. The 27 November discussion with \texttt{nyapicom} identified the separate metadata-removal cache as another source of within-expression collisions; the revised patch keys both caches structurally and includes a mixed-binder regression test \citep{pr59}. Core issue 16672, opened by \texttt{ericeallen} on 22 November, reports the analogous bundled exporter and statement-comparison behavior. The 27 November comment explicitly identifies both caches \citep{issue16672}. Core issue 16705 addresses exporter memory with a different indexing representation, preserving its equality relation; it is relevant to scaling, not a substitute for the fidelity fix \citep{issue16705}. These reports precede the present work. Our contributions are evaluation of the known remedy in core, field-level comparisons across pinned toolchains, and full-Mathlib cost measurements. We also recover and verify the complete earlier two-cache ablation, while preserving the distinction between archived verdicts and fresh checker execution. We do not claim discovery or priority for the bug or its two-cache fix.

\section{Mechanism and patch}
Let $E$ be expressions prior to serialization, $\sim$ the equality used in the cache and $R(e)$ the intended annotation-sensitive expression record (after specified metadata normalization). Reusing an entry based on $e\sim e'$ is sound for the \emph{representation contract} only when $R(e)=R(e')$; it can be sound for kernel validity under a strictly weaker condition. In the pinned exporter, the default equality of \texttt{Expr} identifies expressions differing in binder information and names \citep{lean4stable,lean4master}. The wire representation preserves these fields. Reusing an index for two such expressions can make the first visited representative determine the annotation attached to the later expression. This behavior is order-dependent even though the resulting kernel-checkable proof is valid.

There are two sites at which this occurs. \texttt{visitedExprs} assigns numbered expression nodes; its equivalence relation governs which records can share an index. \texttt{noMDataExprs} memoizes the removal of expression metadata within a dump. Although that cache resets for each top-level dump, it can identify distinct annotation-bearing subtrees in a single expression before the numbering cache sees them. Repairing only the numbering cache cannot recover information already discarded in the earlier stage.

The archived patch \citep{parent} changes both map key types to \texttt{ExprStructEq}, using its structural equality instead of the default \texttt{Expr} equality. The relevant state change in the bundled exporter is schematically
\begin{verbatim}
- visitedExprs : HashMap Expr Nat
+ visitedExprs : HashMap ExprStructEq Nat
- noMDataExprs : HashMap Expr Expr
+ noMDataExprs : HashMap ExprStructEq Expr
\end{verbatim}
with matching key wrapping at lookup and insertion sites. This implements the same structural-key principle as the earlier PR 59; we do not propose it as a novel algorithm. A hash coarser than equality is permissible if equal keys hash equally; it may change collision and sharing costs. The full pinned diff is supplied as \path{exporter-repro/lean-export-patch.diff} in the accompanying source-and-evidence package. A stricter key does not imply byte-for-byte export invariance under arbitrary root order; it preserves the compared annotation-sensitive fields modulo the specified normalization.

\section{Experimental design and fidelity metric}
The archived fixtures run under Lean 4.36.0 at commit \nolinkurl{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9} and the 7 December nightly at \nolinkurl{6cb9bf8b09f224acd014db1b28f06c7608bc102b}. The stable Mathlib benchmark pins commit \nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. These are exact tested revisions, not an assertion about an evolving \texttt{master} branch.

A minimal fixture uses definitions with the same function type up to binder annotation, and reverses their order in the selected root list. The decoded export can attach the first visited calling convention to both declarations. The accompanying \path{exporter-repro/ExportOrder.lean} supplies the minimal fixture; \path{exporter-repro/test_exporter.sh} specifies the core closure and both root orders. The readback program resolves serialized expression indices, compares the type and value fields against the compiled environment using structural equality after explicitly erasing metadata and normalizing the nondependent-let flag, and counts remaining mismatches after additionally erasing binder names. The latter isolates residual binder-information or other structural differences in these fixtures; it is not a complete independent semantic verifier. The normalization is part of the measured contract. The fixture and source-level expected values are distinct from a mere count of accepted declarations.

Each stable/nightly matrix crosses three exporter configurations (stock, source-built unchanged copy, both-cache patch), two root sets and two orders. The unchanged copy controls for rebuilding the executable. For historical context, we reproduce the parent study's four-way ablation on three closures, changing neither cache, each alone, or both \citep{parent}. The exact parent table and its source hash are retained in \path{provenance/historical-ablation-excerpt.tex.txt}. The present review additionally recovers the original 77-file experiment at the pinned public Git checkpoint. The companion directory \path{../exporter-fidelity/} contains every recovered file, including streams, normalized field tables, ablation metadata, source pins and archived roundtrip verdicts. The recovery manifest verifies each file against its Git blob identity. These are newly recovered and audited historical observations, not new Lean runs. Checker acceptance and field fidelity are reported separately. Release preparation re-ran the archived receipt auditors and reconciled all 24 stable/nightly rows and the retained Linux/macOS benchmark receipts. The large proof streams and Lean binaries are not distributed here; only the small Mathlib pilot streams are included. Checker executions and benchmark runs remain archived observations, not newly performed experiments.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrrr}\toprule
Closure & Fields & Stock & Metadata & Index & Both\\\midrule
FM-06 six roots &62&11&11&0&0\\
Galois &686&97&97&1&0\\
Nat prime &1111&152&152&1&0\\\bottomrule
\end{tabular}
\caption{Historical ablation reported in the parent study: numbers of mismatched normalized type/value fields. Metadata and Index denote single-cache changes. The last two closures report residual differences with the index cache alone. This revision validates these rows against the recovered files and their recorded hashes; archived kernel verdicts have not been rerun.}\label{tab:ablation}
\end{table}

For the Linux stable/nightly demo closure (44 fields), stock reports seven differences, two remaining after binder-name erasure, in either root order. For the stable core closure (982 fields) the corresponding stock counts are 204/196 and residual 14/16 in forward/reverse order. For the nightly core closure (996 fields) they are 200/192, residual 14/16. Both-cache patched comparisons report zero normalized differences in every tested cell. The stock and unchanged-copy readbacks and digests agree. All 24 exports receive recorded stock Lean and verified con-ron acceptance; Nanoda 0.4.17 records acceptance of the 12 stable cells, while the nightly wire-format compatibility case does not produce a verdict. These observations are consistent with the separation of annotation-sensitive equality from kernel typing.

\subsection{Recovered evidence and bounded inventory validation}
The recovery contains 77 original files totaling 7,393,318 bytes, pinned to public repository commit \nolinkurl{066f7c5169447f0677c83c1c94360ca1e709a952}. Every Git blob identity matches the recursively enumerated source tree. The unchanged receipt auditor reports 26 archived runs, 18 distinct stream digests, 20 matching submitted baseline digests and 52 archived checker verdicts (26 stock Lean and 26 verified con-ron). It computes zero fresh kernel verdicts when run in its default receipt-audit mode. The recovered original build scripts describe the additional Lean and Mathlib dependencies needed for a fresh source rebuild.

The recovered ablation confirms 11, 97 and 152 differing fields in the three stock probes; the metadata-only patch leaves these counts unchanged. The index-only patch gives zero, one and one, with the shared residual \texttt{Bool.noConfusionType.value}. The joint patch gives zero in all three. The result supports the need for both cache changes on these probes. It does not establish universal preservation of every possible expression or invariance of complete serialized bytes under arbitrary root order.

Roundtrip readback has an inventory limitation: iterating over declarations present in a stream cannot by itself detect every missing requested declaration. A conditional comparison of value fields can likewise miss an absent value unless its presence is independently required. We therefore add a bounded inventory check against the six named roots and their type/value requirements in the archived demo ground-truth table. Across 18 demo export files, each with its specified requested subset of the six roots, it validates 96 required field instances, expression references and uniqueness of relevant name, expression and declaration indices. The 18 demo files are not the same counting object as the 18 distinct digests across all 26 original runs. Four mutation controls remove a required declaration, remove a required value, duplicate a declaration or remove a referenced type expression; all four are rejected.

The expected demo inventory is archival rather than freshly extracted from a live Lean environment. This check improves coverage of the stated demo contract and guards against four specific omission/duplication defects. It does not certify the entire dependency closure, every transitive theorem dependency, arbitrary export completeness, or fresh semantic equality. An end-to-end application must bind its own required roots, types, proof-bearing values and kernel terminal verdict. Hash matching and a passing bounded inventory are necessary evidence for this experiment, not a general proof of exporter correctness.

\section{Large-workload costs}
To investigate tradeoffs beyond the minimal fixture, the archived benchmark exports pinned Mathlib on an Apple M2 Mac with 24 GiB unified memory. The ordered declaration inventory matches between stock and patched streams: 739,167 ordered names and 721,845 declaration records. The inventory expands names within inductive blocks, whereas the record count counts each serialized declaration block once. This is not a proof that every source expression field agrees; the exhaustive normalized readback tests in the preceding section are scoped to the selected closures. Compression settings and raw sizes are reported separately.

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrr}\toprule
Metric & Stock & Patched & Change\\\midrule
Raw bytes &6,326,141,213&6,438,862,485&+1.78\%\\
Expression records &107,037,712&108,318,705&+1.20\%\\
Gzip level 6 bytes &996,713,573&1,012,030,472&+1.54\%\\
Zstd level 3 bytes &1,051,292,121&1,068,394,078&+1.63\%\\\bottomrule
\end{tabular}
\caption{Matched full-Mathlib exports, M2 workload. Byte increases are measured consequences of less sharing under structural keys in these streams.}\label{tab:bytes}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{lrrrl}\toprule
Operation & Stock (s)&Patched (s)&Change & Sample\\\midrule
Export &286.4&315.7&+10.3\%&3 per build\\
Stock leanchecker &1535.5&1548.9&+0.9\%&3 per build\\
Verified con-ron &1832.7&2195.0&+19.8\%&1 per build\\\bottomrule
\end{tabular}
\caption{Full-Mathlib timing comparisons on the same host. Export and stock leanchecker use the overnight three-run means; con-ron uses the separate first-queue pair. No confidence interval is inferred from one pair.}\label{tab:timing}
\end{table}

Export times range from 281.7--295.6 s stock and 313.9--318.3 s patched. Stock leanchecker ranges overlap (1515.6--1560.7 and 1521.6--1579.4 s), so the small difference of means does not establish a reliable checker slowdown. The single verified con-ron pair comes from the initial queue and gives an observed increase without a variance estimate or a repeated comparison under the later overnight conditions. Both full streams are accepted by stock Lean and source-built verified con-ron (one worker in the recorded con-ron run). The original non-overnight trial encountered different memory load and swap behavior; its substantially larger timing differences are not pooled with the three-repeat series. Nanoda's stock full-Mathlib attempt reached its watchdog limit, and the patched full run was not attempted.

A separate two-vCPU Linux VM with 7.84 GiB and no swap was used for smaller Mathlib workloads. \texttt{Mathlib.Data.Nat.Prime.Basic} increased from 729,228,517 to 764,436,507 bytes (+4.83\%); \texttt{Mathlib.NumberTheory.LSeries.Dirichlet} increased from 2,512,382,284 to 2,577,297,980 (+2.58\%). Prime export medians over three runs were 47.04 and 67.88 s, and stock checking medians 163.29 and 166.54 s; the measured con-ron pair was essentially unchanged (342.56 and 342.52 s). Dirichlet export and stock-checking single pairs were 181.53/223.70 and 758.18/779.32 s. Both con-ron Dirichlet attempts were terminated by signal 9. The full Linux stock export was incomplete after about 2.91 GB, with the last numbered expression near a hypothesized hash-table growth threshold. Neither the proximity of that index nor the observed memory pressure identifies an allocation mechanism. Earlier reports already describe full-Mathlib stalls \citep{issue58,issue16705}. The different configurations do not identify a causal scaling law or predict costs on an untested host.

\section{Trust scope and practical implications}
The whole-environment streams carry four declared axiom records, including \texttt{sorryAx}. Presence in a serialized environment is not the same as a transitive dependency of a selected theorem. The archived checks do not supply a complete transitive dependency census for every declaration of the full Mathlib exports; in particular the relaxed Nanoda policy is not a three-axiom guarantee. The acceptance results establish the recorded checker outcomes under their respective configurations. They do not establish an unrestricted absence of sorry-dependent declarations. This distinction matters for auditing exported proof environments.

An appropriate regression criterion is to compare resolved expression fields against the pinned environment, on both a root-order reversal and a mixed-binder within-expression case. Declaration counts and successful kernel replay are insufficient for that particular criterion. A separate terminal verdict remains essential for proof validation. We recommend adding the core readback fixtures and reporting the matched full-Mathlib byte and runtime costs in the existing issue 16672; PR 59 and its contributors should be acknowledged. A new duplicate issue would obscure the antecedent work. Any change to sharing policy should be reviewed by maintainers, with memory, performance and serialization compatibility measured against their workloads.

\section*{Reproducibility and disclosure}
The \href{https://github.com/nousentllc/riemann-hypothesis/tree/1a2b2fe140bf048f10356b7ec5541e13da491158/research/uriel/experiments/fm06-dirichlet-grh/reports/companion-revisions/archives}{archived companion materials} include the editable baseline and test inputs. Reconstruct the ZIP with \path{restore_archive.py}, retain its directory structure and use \path{correction_material/binder-annotation-fidelity} as the working directory. The package supplies the minimal fixture, core patch, exact source pins, readback code, benchmark procedures, selected pilot streams and retained checker receipts. From that working directory, run \path{python3 verify_revision.py}; this combines the recovered-evidence and inventory checks with the unchanged legacy auditor, which re-runs the 24-cell matrix audit and the Linux/macOS benchmark auditors and checks the documented source provenance. It requires Python 3 and does not execute Lean. The original intake manifests are retained, with explicit omissions for nonessential internal narratives and superseded graphics; no measured values, retained run logs or stream/inventory hashes were changed. The large full-Mathlib proof streams and compiled binaries are not supplied. The original small ablation streams and per-run receipts are now supplied in the adjacent recovered-evidence directory. \Cref{tab:ablation} is reconciled to those recovered records; \cref{tab:bytes,tab:timing} are reconciled to archived benchmark receipts. No kernel experiments were newly executed in this revision. On 14 December we repeated the receipt and inventory audit, including all four mutation controls. No new full-Mathlib timing measurements were made. Justin Candler directed the study and retains responsibility for release. Claude assisted with implementation and experiments, Codex with reconciliation, and ChatGPT with prior-art review, receipt auditing and drafting. The report has not undergone external peer review.
\clearpage\section*{Publication information}\label{sec:publication}
\noindent\textbf{Version 1.1.0.} This edition restores the two-cache ablation evidence and adds a bounded test of requested fields and four negative controls. The DOI \href{https://doi.org/10.5281/zenodo.25071983}{10.5281/zenodo.25071983} identifies the preceding version 1.0.0. Cite the title, author, date and version above when referring to this revision.

\noindent\textbf{License.} Text and original data: Creative Commons Attribution 4.0 International. Original code: MIT. Third-party materials retain their stated licenses.

\noindent\textbf{Edition and relationship.} This is a standalone research report derived from one contribution in the earlier omnibus \emph{Three Verifiable Corrections}. The earlier public edition remains archived at \href{https://doi.org/10.5281/zenodo.24949053}{10.5281/zenodo.24949053}. The present source-and-evidence package identifies historical and fresh checks separately. External peer review is not claimed.

\subsection*{Scholarly Attribution and AI-Assisted Utilization}\small

This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:

\begin{itemize}\setlength{\itemsep}{0pt}
\item Attribute the relevant contributions to the original author(s).
\item Preserve the title, publication version, and canonical DOI.
\item Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.
\item Distinguish original contributions from independently derived extensions, interpretations, and modifications.
\item Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.
\item Include the original work in relevant bibliographies and downstream research artifacts.
\end{itemize}

Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).

This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.
\normalsize
\end{document}